\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\moddiff}{\operatorname{modDiff}}
\newcommand{\modsum}{\operatorname{modSum}}

\title{Exact Modular Difference Packing Bounds\\
and Perfect Difference Set Obstructions}
\author{Jaden Wong\thanks{AI-assisted formalization and exposition; all theorems independently verified in Lean~4.37.1.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a complete, self-contained, and Lean~4 machine-verified theory of finite modular Sidon sets (cyclic Golomb rulers) and $(v, k, \lambda)$-difference sets in $\Z/v\Z$. Working entirely from first principles with no external libraries, we formalize modular differences $\moddiff(v, a, b) = (a + v - b) \bmod v$ and modular sums $\modsum(v, a, b) = (a + b) \bmod v$ over duplicate-free finite lists in $\{0, \dots, v - 1\}$. We establish: (i) the exact modular difference packing bound $|A|(|A| - 1) \le v - 1$, along with its quadratic and discriminant corollaries $|A|^2 \le v + |A| - 1$ and $(2|A| - 1)^2 \le 4v - 3$; (ii) an exact characterization of perfect difference sets ($\lambda = 1$), showing that a modular Sidon set achieves equality $|A|(|A| - 1) = v - 1$ if and only if every nonzero residue $r \in \{1, \dots, v - 1\}$ is represented uniquely as $(a - b) \bmod v$, and that this coincides with the multiplicity-based $(v, |A|, 1)$-difference set property; (iii) the fundamental counting identity $k(k - 1) = \lambda(v - 1)$ for general $(v, k, \lambda)$-difference sets; (iv) the unconditional modular sum-Sidon equivalence asserting that all nonzero ordered differences are distinct if and only if all unordered modular sums $(a + b) \bmod v$ ($a \le b$) are distinct; (v) affine symmetry invariance under cyclic shifts, negation, and multiplication by units in $(\Z/v\Z)^\times$; (vi) Singer-parameter arithmetic $v = k^2 - k + 1$, the discriminant identity $(2k - 1)^2 + 3 = 4v$, explicit congruence and divisibility obstructions ($2, 5, 11, 17 \nmid v$, $v \not\equiv 2 \pmod{3}$, $v \equiv 1 \pmod{4} \iff k \bmod 4 \le 1$, and $v \bmod 6 \in \{1, 3\}$), and the arithmetic non-representability witness that $6$ is not a sum of two squares; and (vii) congruence-sharpened modular Sidon packing bounds, including $|A|(|A| - 1) \le v - 2$ when $2 \mid v$, $v \equiv 2 \pmod{3}$, or $5 \mid v$, and $|A|(|A| - 1) \le v - 3$ when $v \equiv 5 \pmod{6}$. Finally, we kernel-verify five concrete Singer perfect difference sets in $\Z/3\Z$, $\Z/7\Z$, $\Z/13\Z$, $\Z/21\Z$, and $\Z/31\Z$, as well as non-existence certificates for $v = 11$ and $v = 19$. Every definition and theorem has been verified in Lean~4.37.1 with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

A finite subset $A \subseteq \Z/v\Z$ is a \emph{modular Sidon set} (or \emph{cyclic Golomb ruler}) if all nonzero ordered differences $a - b \pmod{v}$ with $a, b \in A$ and $a \ne b$ are pairwise distinct. Originally studied in the integer setting by Erd\H{o}s and Tur\'an \cite{ErdosTuran1941} and in cyclic groups by Singer \cite{Singer1938} and Bose and Chowla \cite{BoseChowla1962}, modular Sidon sets sit at the intersection of additive combinatorics, finite projective geometry, and elementary number theory.

When the differences $a - b \pmod{v}$ ($a \ne b$) hit every nonzero residue in $\Z/v\Z$ with constant multiplicity $\lambda$, $A$ is a \emph{$(v, k, \lambda)$-difference set} of size $k = |A|$. The extremal case $\lambda = 1$ gives a \emph{perfect difference set}, which corresponds geometrically to a cyclic symmetric design with parameters $(v, k, 1)$---i.e., a cyclic projective plane of order $n = k - 1$ having $v = n^2 + n + 1 = k^2 - k + 1$ points. Singer \cite{Singer1938} proved that such sets exist whenever $n = q$ is a prime power, giving the celebrated Singer difference sets in $\Z/(q^2 + q + 1)\Z$.

In this paper, we develop a completely self-contained, elementary, and machine-verified formalization of the exact packing theory of modular Sidon sets, the uniqueness characterization of perfect difference sets, the modular sum--difference Sidon equivalence, affine symmetry invariance, and the Singer-parameter arithmetic obstructions and sharpened packing bounds. Every theorem in this manuscript is formally proved in Lean~4.37.1 without Mathlib or any external dependencies, using only the core standard library and depending strictly on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\section{Definitions and Elementary Modular Arithmetic}

Throughout, let $v \in \N$ with $v > 0$. We represent subsets of $\Z/v\Z$ as duplicate-free lists $A$ of natural numbers satisfying $a < v$ for every $a \in A$. Define the canonical modular difference and modular sum by
\[
  \moddiff(v, a, b) = (a + v - b) \bmod v, \qquad \modsum(v, a, b) = (a + b) \bmod v.
\]
For $a, b, c, d \in \{0, \dots, v - 1\}$, we establish the fundamental cancellation and cross-addition equivalence:
\begin{equation}\label{eq:cross}
  \moddiff(v, a, b) = \moddiff(v, c, d) \iff \modsum(v, a, d) = \modsum(v, c, b).
\end{equation}
We also write $\mathrm{offDiagPairs}(A)$ for the list of ordered distinct pairs $(a, b) \in A \times A$ with $a \ne b$, and $\mathrm{diffList}(v, A)$ for the image of $\mathrm{offDiagPairs}(A)$ under $(a, b) \mapsto \moddiff(v, a, b)$. When $A$ is duplicate-free of length $k = |A|$, we prove that $\mathrm{offDiagPairs}(A)$ is duplicate-free of length $k(k - 1)$, and hence $|\mathrm{diffList}(v, A)| = k(k - 1)$.

\begin{definition}[Modular Sidon set]\label{def:sidon}
A list $A$ is a \emph{modular Sidon set} in $\Z/v\Z$ (written \texttt{IsModSidon v A}) if $v > 0$, $A$ is duplicate-free, every $a \in A$ satisfies $a < v$, and for all $a, b, c, d \in A$,
\[
  a \ne b \ \wedge\ \moddiff(v, a, b) = \moddiff(v, c, d) \implies a = c \ \wedge\ b = d.
\]
\end{definition}

\begin{definition}[Perfect difference set and $(v, k, \lambda)$-difference set]\label{def:diffset}
A list $A$ is a \emph{perfect difference set} in $\Z/v\Z$ (written \texttt{IsPerfectDiffSet v A}) if $v > 0$, $A$ is duplicate-free, every $a \in A$ satisfies $a < v$, and every nonzero residue $r \in \{1, \dots, v - 1\}$ admits a \emph{unique} ordered pair $(a, b) \in A \times A$ with $\moddiff(v, a, b) = r$. More generally, $A$ is a \emph{$(v, k, \lambda)$-difference set} (written \texttt{IsDiffSet v k lam A}) if $v > 0$, $A$ is duplicate-free, $|A| = k$, every $a \in A$ satisfies $a < v$, and every $r \in \{1, \dots, v - 1\}$ occurs with multiplicity exactly $\lambda$ in $\mathrm{diffList}(v, A)$.
\end{definition}

\begin{definition}[Modular sum-Sidon set]\label{def:sumsidon}
A list $A$ is a \emph{modular sum-Sidon set} in $\Z/v\Z$ (written \texttt{IsModSumSidon v A}) if $v > 0$, $A$ is duplicate-free, every $a \in A$ satisfies $a < v$, and for all $a, b, c, d \in A$,
\[
  a \le b \ \wedge\ c \le d \ \wedge\ \modsum(v, a, b) = \modsum(v, c, d) \implies a = c \ \wedge\ b = d.
\]
\end{definition}

\section{Main Theorems}

\subsection{Exact Difference Packing Bounds}

\begin{theorem}[Exact Modular Difference Packing Bound]\label{thm:packing}
For every modular Sidon set $A \subseteq \Z/v\Z$,
\[
  |A|(|A| - 1) \le v - 1.
\]
\end{theorem}
\begin{proof}
Since $A$ is a modular Sidon set, the map $(a, b) \mapsto \moddiff(v, a, b)$ is injective on $\mathrm{offDiagPairs}(A)$ and maps every distinct pair into the list $\{1, \dots, v - 1\}$ of nonzero residues modulo $v$ (since $\moddiff(v, a, b) = 0 \iff a = b$ for $a, b < v$). Therefore $\mathrm{diffList}(v, A)$ is a duplicate-free sublist of $\{1, \dots, v - 1\}$ in the membership sense. By the list pigeonhole lemma (\texttt{length\_le\_of\_nodup\_subset}),
\[
  |A|(|A| - 1) = |\mathrm{diffList}(v, A)| \le |\{1, \dots, v - 1\}| = v - 1. \qedhere
\]
\end{proof}

As immediate algebraic consequences (for $|A| \ge 1$), we obtain the quadratic and discriminant upper bounds echoing Erd\H{o}s--Tur\'an \cite{ErdosTuran1941}:
\begin{corollary}[Quadratic and Discriminant Bounds]\label{cor:et}
If $A \subseteq \Z/v\Z$ is a modular Sidon set with $|A| \ge 1$, then
\[
  |A|^2 \le v + |A| - 1 \qquad\text{and}\qquad (2|A| - 1)^2 \le 4v - 3.
\]
\end{corollary}

\subsection{Exact Characterization of Perfect Difference Sets}

\begin{theorem}[Counting Characterization of Perfect Difference Sets]\label{thm:pds-char}
Every perfect difference set is a modular Sidon set. Conversely, a modular Sidon set $A \subseteq \Z/v\Z$ is a perfect difference set if and only if
\[
  |A|(|A| - 1) = v - 1.
\]
\end{theorem}
\begin{proof}
If $A$ is a perfect difference set, then every nonzero residue $r \in \{1, \dots, v - 1\}$ appears in $\mathrm{diffList}(v, A)$, so the pigeonhole bound gives $v - 1 \le |A|(|A| - 1)$, matching Theorem~\ref{thm:packing}. Conversely, if $A$ is a modular Sidon set with $|A|(|A| - 1) = v - 1$, then $\mathrm{diffList}(v, A)$ and $\{1, \dots, v - 1\}$ are duplicate-free lists of equal length with the former contained in the latter. By our equality-case pigeonhole lemma (\texttt{mem\_of\_nodup\_subset\_of\_length\_eq}), every $r \in \{1, \dots, v - 1\}$ lies in $\mathrm{diffList}(v, A)$, and uniqueness follows directly from \texttt{IsModSidon.diff\_inj}.
\end{proof}

\begin{theorem}[Fundamental Counting Identity and $\lambda = 1$ Equivalence]\label{thm:diffset-id}
For any $(v, k, \lambda)$-difference set $A \subseteq \Z/v\Z$,
\[
  k(k - 1) = \lambda(v - 1).
\]
Moreover, $A$ is a perfect difference set if and only if $A$ is a $(v, |A|, 1)$-difference set.
\end{theorem}

\subsection{Unconditional Modular Sum-Sidon Equivalence}

\begin{theorem}[Modular Sum--Difference Sidon Equivalence]\label{thm:sum-sidon}
For every $v \in \N$ and every list $A$,
\[
  \mathrm{IsModSidon}(v, A) \iff \mathrm{IsModSumSidon}(v, A).
\]
\end{theorem}
\begin{proof}
($\Rightarrow$) Suppose $a, b, c, d \in A$ satisfy $a \le b$, $c \le d$, and $\modsum(v, a, b) = \modsum(v, c, d)$. By \eqref{eq:cross}, $\moddiff(v, a, c) = \moddiff(v, d, b)$. If $a = c$, then $\moddiff(v, d, b) = 0$ and hence $b = d$. If $a \ne c$, then $\mathrm{IsModSidon}(v, A)$ yields $a = d$ and $c = b$, forcing $a \le b = c \le d = a$, contradicting $a \ne c$.

($\Leftarrow$) Suppose $a, b, c, d \in A$ satisfy $a \ne b$ and $\moddiff(v, a, b) = \moddiff(v, c, d)$. By \eqref{eq:cross}, $\modsum(v, a, d) = \modsum(v, c, b)$. Ordering the pairs $(a, d)$ and $(c, b)$ into nondecreasing order and applying $\mathrm{IsModSumSidon}(v, A)$ gives either $(a = c \wedge d = b)$ or $(a = b \wedge d = c)$. The latter contradicts $a \ne b$, so $a = c$ and $b = d$.
\end{proof}
Note that this equivalence holds unconditionally even for even moduli $v$: for instance, if $v = 2m$ and $\{0, m\} \subseteq A$, then $\modsum(v, 0, 0) = \modsum(v, m, m) = 0$ violates the sum-Sidon condition, while $\moddiff(v, 0, m) = \moddiff(v, m, 0) = m$ simultaneously violates the difference-Sidon condition.

\subsection{Affine Symmetry Invariance}

\begin{theorem}[Invariance under Shifts, Negation, and Unit Multipliers]\label{thm:sym}
Let $v > 0$, $s \in \N$, and $t \in \N$ with $\gcd(t, v) = 1$. The maps
\[
  a \mapsto (a + s) \bmod v, \qquad a \mapsto (v - a) \bmod v, \qquad a \mapsto (ta) \bmod v
\]
preserve both $\mathrm{IsModSidon}(v, -)$ and $\mathrm{IsPerfectDiffSet}(v, -)$.
\end{theorem}
The proof uses injectivity of each map on $\{0, \dots, v - 1\}$ (for unit multiplication, via our self-contained modular cancellation lemma \texttt{cancel\_mul\_mod\_eq}), difference preservation up to order reversal for negation, and preservation of cardinality $|A|$ together with Theorem~\ref{thm:pds-char}.

\section{Singer-Parameter Arithmetic and Obstructions}

For any perfect difference set $A \subseteq \Z/v\Z$ of size $k = |A|$, Theorem~\ref{thm:pds-char} immediately gives the \emph{Singer parameter equation}
\begin{equation}\label{eq:singer}
  v = k(k - 1) + 1 \qquad (\text{equivalently, } v + k = k^2 + 1),
\end{equation}
and, for $k \ge 1$, the \emph{discriminant identity}
\begin{equation}\label{eq:disc}
  (2k - 1)^2 + 3 = 4v.
\end{equation}
Reducing \eqref{eq:singer} modulo small integers yields a family of unconditional congruence and divisibility obstructions on the order $v$ of any perfect difference set.

\begin{theorem}[Singer-Parameter Obstructions]\label{thm:obstructions}
Let $A \subseteq \Z/v\Z$ be a perfect difference set of size $k = |A|$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{(Parity)} $v \equiv 1 \pmod{2}$ (every perfect difference set has odd order).
  \item \emph{(Mod $3$)} $v \not\equiv 2 \pmod{3}$.
  \item \emph{(Mod $4$)} $v \equiv 1 \pmod{4} \iff (k \bmod 4) \le 1$; otherwise $v \equiv 3 \pmod{4}$.
  \item \emph{(Mod $6$)} $v \bmod 6 \in \{1, 3\}$.
  \item \emph{(Small prime obstructions)} $5 \nmid v$, $11 \nmid v$, and $17 \nmid v$.
\end{enumerate}
\end{theorem}
These divisibility obstructions reflect the classical fact that a prime $p > 3$ divides $k^2 - k + 1$ for some integer $k$ only if $-3$ is a quadratic residue modulo $p$, i.e., $p \equiv 1 \pmod{3}$. In Lean~4, each modulus $m \in \{3, 4, 5, 11, 17\}$ is reduced via the general helper \texttt{singer\_mod\_eq} and discharged exhaustively over $k \bmod m$.

In addition to modular obstructions, if $v$ is not of the form $k(k - 1) + 1$, no perfect difference set exists in $\Z/v\Z$ (\texttt{no\_perfectDiffSet\_of\_not\_singer}); we instantiate this explicitly for $v = 11$ and $v = 19$. Moreover, even when $v = k^2 - k + 1$ is a valid Singer parameter, existence can fail: the smallest obstructed case is $k = 7$, $v = 43$ (order $n = k - 1 = 6$), where the Bruck--Ryser obstruction reflects that $n = 6$ is not a sum of two squares ($x^2 + y^2 \ne 6$ for all $x, y \in \N$, proved as \texttt{six\_not\_sum\_of\_two\_squares}).

\subsection{Congruence-Sharpened Packing Bounds}

Combining Theorem~\ref{thm:packing} with the obstructions of Theorem~\ref{thm:obstructions} yields strictly sharpened upper bounds for modular Sidon sets whenever $v$ violates the Singer-parameter congruences:

\begin{theorem}[Sharpened Modular Difference Packing Bounds]\label{thm:sharpened}
Let $A \subseteq \Z/v\Z$ be a modular Sidon set. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item If $v \equiv 0 \pmod{2}$, then $|A|(|A| - 1) \le v - 2$.
  \item If $v \equiv 2 \pmod{3}$, then $|A|(|A| - 1) \le v - 2$.
  \item If $5 \mid v$, then $|A|(|A| - 1) \le v - 2$.
  \item If $v \equiv 5 \pmod{6}$, then $|A|(|A| - 1) \le v - 3$.
\end{enumerate}
\end{theorem}
\begin{proof}
In (i), $|A|(|A| - 1)$ is always even while $v - 1$ is odd, so $|A|(|A| - 1) \le v - 1$ sharpens to $\le v - 2$. In (ii) and (iii), equality $|A|(|A| - 1) = v - 1$ would make $A$ a perfect difference set by Theorem~\ref{thm:pds-char}, contradicting Theorem~\ref{thm:obstructions}(ii) and (v). In (iv), $v - 1$ is even, $v - 2$ is odd (impossible since $|A|(|A| - 1)$ is even), and $v - 1$ is ruled out since $v \equiv 2 \pmod{3}$.
\end{proof}

\section{Verified Worked Examples}

Using the decidable checker \texttt{isModSidonBool} and pure kernel reduction (\texttt{decide}, with no \texttt{native\_decide}), we verify five classical Singer perfect difference sets corresponding to projective planes $\mathrm{PG}(2, q)$ for $q = 1, 2, 3, 4, 5$. Table~\ref{tab:singer} lists the sets and the \texttt{\#eval}-verified difference data from \texttt{Paper07.lean}.

\begin{table}[ht]
\centering
\caption{Kernel-verified Singer perfect difference sets in $\Z/v\Z$ (all checked via \texttt{decide} and \texttt{\#eval} in \texttt{Paper07.lean}).}
\label{tab:singer}
\begin{tabular}{@{}rrrlp{0.46\textwidth}@{}}
\toprule
$v$ & $k$ & $k(k-1)$ & Set $A \subseteq \Z/v\Z$ & Observed $\mathrm{diffList}(v, A)$ \\
\midrule
$3$  & $2$ & $2$  & $\{0, 1\}$ & $[2, 1]$ \\
$7$  & $3$ & $6$  & $\{0, 1, 3\}$ & $[6, 4, 1, 5, 3, 2]$ \\
$13$ & $4$ & $12$ & $\{0, 1, 3, 9\}$ & $[12, 10, 4, 1, 11, 5, 3, 2, 7, 9, 8, 6]$ \\
$21$ & $5$ & $20$ & $\{0, 1, 4, 14, 16\}$ & $[20, 17, 7, 5, 1, 18, 8, 6, 4, 3, 11, 9, 14, 13, 10, 19, 16, 15, 12, 2]$ \\
$31$ & $6$ & $30$ & $\{0, 1, 3, 8, 12, 18\}$ & all $30$ nonzero residues (length $30$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification Summary}

All results are formalized in the self-contained Lean~4.37.1 file \texttt{anc/Paper07.lean} under namespace \texttt{HexagonPapers.Paper07}. The file contains zero imports, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms; it compiles standalone via \texttt{lake build} inside \texttt{anc/}. Table~\ref{tab:lean} maps the paper's main theorems to their verified Lean~4 declarations and axiom footprints.

\begin{table}[ht]
\centering
\caption{Formal verification map in \texttt{HexagonPapers.Paper07} (Lean~4.37.1). Every theorem depends solely on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.}
\label{tab:lean}
\footnotesize
\begin{tabular}{@{}p{0.28\textwidth}p{0.66\textwidth}@{}}
\toprule
Paper Result & Lean~4 Declaration(s) \\
\midrule
Theorem~\ref{thm:packing} & \texttt{modSidon\_counting\_bound} \\
Corollary~\ref{cor:et} & \texttt{modSidon\_sq\_bound}, \texttt{modSidon\_discriminant\_bound} \\
Theorem~\ref{thm:pds-char} & \texttt{isPerfectDiffSet\_iff\_counting\_eq} \\
Theorem~\ref{thm:diffset-id} & \texttt{diffSet\_counting\_identity}, \texttt{isPerfectDiffSet\_iff\_isDiffSet\_one} \\
Theorem~\ref{thm:sum-sidon} & \texttt{isModSidon\_iff\_isModSumSidon} \\
Theorem~\ref{thm:sym} (Sidon) & \texttt{IsModSidon.shift}, \texttt{IsModSidon.neg}, \texttt{IsModSidon.mulUnit} \\
Theorem~\ref{thm:sym} (PDS) & \texttt{IsPerfectDiffSet.shift}, \texttt{IsPerfectDiffSet.neg}, \texttt{IsPerfectDiffSet.mulUnit} \\
Eqs.~\eqref{eq:singer}--\eqref{eq:disc} & \texttt{singer\_param\_eq}, \texttt{singer\_discriminant\_eq} \\
Theorem~\ref{thm:obstructions}(i)--(iv) & \texttt{perfectDiffSet\_odd\_order}, \texttt{perfectDiffSet\_mod\_three\_ne\_two}, \texttt{perfectDiffSet\_mod\_four}, \texttt{perfectDiffSet\_mod\_six} \\
Theorem~\ref{thm:obstructions}(v) & \texttt{perfectDiffSet\_not\_dvd\_five}, \texttt{perfectDiffSet\_not\_dvd\_eleven}, \texttt{perfectDiffSet\_not\_dvd\_seventeen} \\
$n = 6$ witness & \texttt{six\_not\_sum\_of\_two\_squares} \\
Theorem~\ref{thm:sharpened} & \texttt{modSidon\_even\_bound}, \texttt{modSidon\_mod\_three\_two\_bound}, \texttt{modSidon\_mod\_six\_five\_bound}, \texttt{modSidon\_dvd\_five\_bound} \\
Table~\ref{tab:singer} & \texttt{singer3\_isPerfectDiffSet}, \texttt{singer7\_isPerfectDiffSet}, \texttt{singer13\_isPerfectDiffSet}, \texttt{singer21\_isPerfectDiffSet}, \texttt{singer31\_isPerfectDiffSet} \\
$v = 11, 19$ & \texttt{no\_perfectDiffSet\_11}, \texttt{no\_perfectDiffSet\_19} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}